\documentclass[aps,prd,reprint,amsmath,amssymb,nofootinbib]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern,graphicx,microtype,xcolor}
\definecolor{links}{HTML}{184B78}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,
  hypertexnames=false,bookmarksnumbered=true,
  pdfauthor={Mihran Vardanyan},
  pdftitle={Rotation and expansion of shear-free dust in arbitrary dimensions},
  pdfkeywords={general relativity, geodesic perfect fluids, shear-free dust, vorticity, expansion, Einstein-Weyl geometry, chronology}]{hyperref}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Lie}{\mathcal L}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\lemmahead}[2]{\par\medskip\noindent\textbf{Lemma #1.}\enspace\textit{#2.}\enspace\ignorespaces}
\begin{document}
\title{Rotation and expansion of shear-free dust in arbitrary dimensions}
\author{Mihran Vardanyan}
\email{mva@icosmos.co.uk}
\affiliation{Butterfly Lemma, San Francisco, California, USA}
\begin{abstract}
We prove that shear-free dust of nonzero density can rotate and expand simultaneously only in two or four spatial dimensions. We give explicit solutions in both cases. For a smooth shear-free geodesic perfect fluid with $\rho+p\ne0$, we recover the classical exclusion in three spatial dimensions and establish it for all spatial dimensions $n\ge5$. The argument requires no spatial symmetry or equation of state. For $n\ge3$, the time and mixed Einstein equations yield a polynomial identity along each fluid line. Comparing degrees isolates $n=4$, where the dust density and squared vorticity both scale as the inverse fourth power of local length. On each connected region with both motions in this dimension, the spatial equations force a constant expansion rate $H=\Theta/4$ with $\Lambda-p=6H^2>0$. We characterize the local solutions by scalar-flat Einstein--Weyl structures with nonvanishing self-dual Faraday form and construct an example whose conformal class admits no hypercomplex triple of orthogonal complex structures. Completeness of the fluid flow toward the shrinking end of such a region forces a contractible closed timelike curve.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

An infinitesimal ball of freely falling dust can grow without changing shape. Can a marked diameter also turn relative to a nonrotating frame? In three spatial dimensions the answer is no. Ellis~\cite{Ellis} established this for dust, and Senovilla, Sopuerta, and Szekeres~\cite{Senovilla} treated geodesic perfect fluids. The restriction depends on dimension. Bassett~\cite{Bassett} reported examples in two and four spatial dimensions and conjectured that these are the only exceptions for shear-free barotropic perfect fluids.

We prove the geodesic case of this dimensional conjecture. The exclusion for $n\ge5$ follows from the time and mixed field equations. In four spatial dimensions, the same equations allow the expansion rate to vary. An explicit metric illustrates why the spatial equations are needed to force a constant rate.

\subsection{Main result}

Throughout, $n\ge2$ counts spatial dimensions. The metric is smooth with signature $(-,+,\ldots,+)$. For constant $\Lambda$ suppose
\[
 G_{ab}+\Lambda g_{ab}=(\rho+p)u_a u_b+p g_{ab},
 \qquad g(u,u)=-1.
\]
Write $h=g+u^\flat\otimes u^\flat$ for the rest metric and $H=\Theta/n$ for the expansion per spatial dimension, with $\Theta=\nabla_a u^a$. Set
\[
 \omega_{ab}=h_a{}^c h_b{}^d\nabla_{[c}u_{d]},\quad
 W=\omega_{ab}\omega^{ab}.
\]
\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{Scaling.pdf}
\caption{Evolution of $(W/\rho)/(W_0/\rho_0)=(a/a_0)^{n-4}$ for dust. The curves for $n=3$ and $5$ show the scaling that a mixed flow would have to satisfy before imposing all the field equations.}\label{fig:scaling}
\end{figure}

Here $8\pi G=1$ and $W$ is the full contraction. Assume $\mu=\rho+p\ne0$. Geodesicity and vanishing shear mean
\[
 u^a\nabla_a u_b=0,\qquad
 h_a{}^c h_b{}^d\nabla_{(c}u_{d)}=Hh_{ab}.
\]
We call an open set a \emph{mixed region} if $H\ne0$ and $W>0$ throughout it. Neither $H$ nor $\mu$ is assigned a sign.

\par\medskip\noindent\textbf{Theorem 1 (Dimensional restriction and rigidity).}
If $n=3$ or $n\ge5$, then $\Theta\,\omega_{ab}=0$ at every event. For $n=2$ and $n=4$, local mixed solutions exist for suitable $\Lambda$.

If $n=4$, then on each connected mixed region $p$ and $H$ are constant and
\begin{equation}
 \Lambda-p=6H^2,\qquad W=\tfrac23(\rho+p)>0. \label{eq:1}
\end{equation}

In particular, shear-free dust with $\Lambda\le0$ cannot rotate and expand simultaneously in any $n\ge3$. Equations \eqref{eq:12}--\eqref{eq:13} below give necessary and sufficient local transverse data for the four-dimensional exception. We impose no spatial symmetry or equation of state.

\subsection{Why the dimension matters}

Along each fluid line a local length scale $a$ obeys $\dot a/a=H$. For dust, $\rho\propto a^{-n}$, whereas the squared vorticity $W$ scales as $a^{-4}$ because the conserved rotation form has two raised indices in the contraction. The powers agree only at $n=4$ (Fig.~\ref{fig:scaling}). At $n=2$ the density drops out of the time component of the trace-reversed equations.

Scaling alone does not require the ratio to be constant. The key step is to use the mixed Ricci equation to constrain spatial variations of the expansion. For $n\ge3$, a conserved norm along each fluid line yields an identity whose two sides have incompatible degrees unless $n=4$.

Hu~\cite{Hu}, Sec.~6.4, states an exclusion for all spacetime dimensions of four or more. The last step of the argument infers equal magnitudes of the off-diagonal entries from equal row norms in every orthonormal frame. Consider
\[
 J_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad M=J_0\oplus J_0 .
\]
Then $MM^T=I$ in every orthonormal frame, yet $|M_{12}|=1$ and $|M_{13}|=0$. Equal row norms therefore do not imply the stated equality. Equation \eqref{eq:16} gives a spacetime counterexample.

Three such blocks are algebraically possible in six spatial dimensions. The obstruction in that case comes from the field equations.

Figure~\ref{fig:proof} outlines the proof. Sections~\ref{sec:reduction} and~\ref{sec:degree} prove the exclusion. Section~\ref{sec:rigid} derives the four-dimensional normal form, and Sec.~\ref{sec:examples} supplies the two existence examples. Section~\ref{sec:geometry} examines the geometry beyond the symmetric family. Section~\ref{sec:chronology} relates the local result to chronology. The proof of Theorem~1 is independent of the computational checks.

\section{Reduction along the fluid flow}\label{sec:reduction}

\lemmahead{1}{Reduction to dust}
If both motions occur at a point, continuity supplies a mixed neighborhood. The Euler equation for a geodesic flow gives $\dd p=-\dot p\,u^\flat$, where a dot means differentiation along $u$. Taking an exterior derivative and restricting to the rest space yields $\dot p\,\omega=0$. Thus $p$ is constant on a connected mixed patch. Put
\[
 \Lambda_*=\Lambda-p,\quad \epsilon=\operatorname{sgn}\mu,\quad
 r=|\mu|^{1/n},\quad a=r^{-1}.
\]
Conservation gives $\dot\mu=-nH\mu$, hence $\dot r=-Hr$. The field equation now has dust form with signed density $\mu$ and cosmological term $\Lambda_*$.

Take proper time $t$ along the flow and labels $x^i$ constant along fluid lines. Geodesicity gives $\Lie_u u^\flat=0$, and shear freedom gives $\Lie_u h=2Hh$. Consequently $u=\partial_t$ and locally
\begin{equation}
 g=-(\dd t-b)^2+a(t,x)^2\gamma_{ij}(x)\dd x^i\dd x^j. \label{eq:2}
\end{equation}
Here $b=b_i(x)\dd x^i$ and $\gamma$ is Riemannian. This tilted metric form is known~\cite{Gurses}. We keep the spatial dependence of $a$, which is fixed for now by the density.

\begin{figure*}[t]
\centering
\includegraphics[width=\linewidth]{Proof.pdf}
\caption{The branches of the proof. For $n=3$ and $n\ge5$, the time and mixed equations suffice. At $n=4$ the spatial equation \eqref{eq:11} rules out the remaining variable expansion rate. The $n=2$ branch is realized directly.}\label{fig:proof}
\end{figure*}

\subsection{Curvature in the adapted frame}

\lemmahead{2}{Ricci projections}
Set $E_i=\partial_i+b_i\partial_t$, $F=\tfrac12\dd b$ and $w_i=E_i\log a$. Then $\omega(E_i,E_j)=F_{ij}$, $[u,E_i]=0$ and $[E_i,E_j]=2F_{ij}u$, so
\begin{equation}
 E_i w_j-E_j w_i=2F_{ij}H. \label{eq:3}
\end{equation}
Spatial contractions below use $\gamma$ unless indicated. Define $F^2=F_{ij}F^{ij}$, $T_{ij}=F_{ik}F_j{}^k$, and
\[
 \mathcal D_i w_j=E_iw_j-\Gamma(\gamma)^k{}_{ij}w_k,\qquad
 J_{ij}=\mathcal D_{(i}w_{j)} .
\]
In particular $W=a^{-4}F^2$. With $h_{ij}=a^2\gamma_{ij}$, the Koszul formula yields
\begin{align*}
 \nabla_{E_i}u=\nabla_u E_i&=A_i{}^kE_k,\quad
 A_i{}^k=H\delta_i^k+a^{-2}F_i{}^k,\\
 \nabla_{E_i}E_j&=L^k{}_{ij}E_k+U_{ij}u,\quad U_{ij}=Hh_{ij}+F_{ij},\\
 L^k{}_{ij}&=\Gamma(\gamma)^k{}_{ij}+\delta_i^kw_j+\delta_j^kw_i-\gamma_{ij}w^k .
\end{align*}

Our convention is $R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$. The time component is $-\partial_t\tr A-\tr(A^2)$. The mixed trace is the horizontal divergence of $A_i{}^j$ with connection $L$, minus $E_i\tr A$. In the skew part the derivative of $a^{-2}$, the trace connection and the lower index connection contribute $-2,n,-2$ times $a^{-2}F_i{}^jw_j$, respectively.

For the spatial calculation, choose normal coordinates of $\gamma$ at the label in question. The quadratic products of $L$ at that point are
\begin{align*}
 L^\ell{}_{ij}L^k{}_{k\ell}&=n(2w_i w_j-|w|^2\gamma_{ij}),\\
 L^\ell{}_{kj}L^k{}_{i\ell}&=(n+2)w_i w_j-2|w|^2\gamma_{ij}.
\end{align*}
The derivatives of $\Gamma(\gamma)$ give the base Ricci tensor.
By \eqref{eq:3}, $\mathcal D_i w_j=J_{ij}+HF_{ij}$, so
\begin{align*}
 E_kL^k{}_{ij}-E_iL^k{}_{kj}
 &=\Ric^\gamma_{ij}-(n-2)J_{ij}\\
 &\quad-(\tr_\gamma J)\gamma_{ij}-nHF_{ij}.
\end{align*}
The spatial trace before symmetrization is
\begin{align*}
 R_{ij}={}& E_k L^k{}_{ij}-E_i L^k{}_{kj}
 + L^\ell{}_{ij} L^k{}_{k\ell}-L^\ell{}_{kj} L^k{}_{i\ell}\\
 &+\dot U_{ij}+U_{ij}\tr A-A_j{}^k U_{ik}-U_{kj} A_i{}^k\\
 &-2 F_{ki} A_j{}^k .
\end{align*}
The frame bracket gives the last term. Together with the terms involving $U$, it contributes
\[
 (\dot H+nH^2)h_{ij}+nHF_{ij}+2a^{-2}T_{ij}.
\]
The $+nHF_{ij}$ cancels the $-nHF_{ij}$ from the derivatives of $L$. We obtain
\begin{align}
 R_{uu}&=-n(\dot H+H^2)+a^{-4}F^2, \label{eq:4}\\
 R_{ui}&=-(n-1)E_iH \notag\\
 &\quad +a^{-2}\big[\nabla_\gamma^jF_{ij}+(n-4)F_i{}^jw_j\big], \label{eq:5}\\
 R_{ij}&=\Ric^\gamma_{ij}-(n-2)(J_{ij}-w_iw_j)\notag\\
 &\quad-\big[\tr_\gamma J+(n-2)|w|^2\big]\gamma_{ij}\notag\\
 &\quad+(\dot H+nH^2)a^2\gamma_{ij}+2a^{-2}T_{ij}. \label{eq:6}
\end{align}

\subsection{A first integral and a transport equation}

\lemmahead{3}{First integral}
Trace reversal requires
\begin{align*}
 R_{uu}&=\frac{(n-2)\mu-2\Lambda_*}{n-1},\qquad R_{ui}=0,\\
 R_{ij}&=\frac{\mu+2\Lambda_*}{n-1}a^2\gamma_{ij}.
\end{align*}
For the exclusion argument take $n\ge3$. Since $\dot r\ne0$, use $(r,x)$ locally. Put $P=H^2$, so $\dot H=-rP_r/2$. Let
\[
 B=F^2/n,\quad D=\frac{2\epsilon}{n(n-1)},\quad
 \lambda=\frac{2\Lambda_*}{n(n-1)} .
\]
Equation \eqref{eq:4} integrates to
\begin{equation}
 P(r,x)=\lambda+C(x)r^2+Dr^n-B(x)r^4 . \label{eq:7}
\end{equation}
Indeed $n(r\partial_r/2-1)$ multiplies $r^k$ by $n(k-2)/2$, with kernel generated by $r^2$. The integration constant $C$ may depend on the label.

\lemmahead{4}{Transport at constant speed}
Define label-dependent $v,K$ and a covector $Y$ by
\[
 v_i=\frac{\nabla_\gamma^jF_{ij}}{n-1},\quad
 K_i{}^j=\frac{n-4}{n-1}F_i{}^j,\quad Y=v+Kw .
\]
The endomorphism $K$ is skew with respect to the $\gamma^{-1}$ inner product. Equation \eqref{eq:5} and $[u,E_i]=0$ imply
\[
 \dot w_i=E_iH=r^2Y_i,\quad \dot Y=r^2KY,
 \quad \partial_t|Y|^2=0 .
\]
Although $w$ can vary along a fluid line, its velocity in the parameter $\dd\tau=r^2\dd t$ has constant norm.

Put $\mathcal A=P_r/r=2C+nDr^{n-2}-4Br^2$, so that $\dot H=-r^2\mathcal A/2$. Differentiating \eqref{eq:7} horizontally, using $E_i r=-rw_i$ and dividing by $r^2$ gives
\begin{equation}
 \mathcal A w+2HY=\dd C-r^2\dd B . \label{eq:8}
\end{equation}
Here $\dd C$ and $\dd B$ are ordinary label derivatives. The factor of two multiplying $HY$ will cancel the $\dot w$ term when we differentiate along the flow.

\section{The dimensional obstruction}\label{sec:degree}

\lemmahead{5}{Worldline identity}
Differentiate \eqref{eq:8} along $u$. The terms $\mathcal A\dot w+2\dot H Y$ cancel. With $\beta=n(n-2)D\ne0$ and $m=n-4$ we have $\dot{\mathcal A}=Hr^2(8B-\beta r^m)$. Divide by $Hr^2$ to obtain
\begin{equation}
 \big[(8B-\beta r^m)I+2K^2\big]w=2(\dd B-Kv). \label{eq:9}
\end{equation}

\begin{figure*}[t]
\centering
\includegraphics[width=\linewidth]{Obstructions.pdf}
\caption{(a) Degrees in Eq.~\eqref{eq:9a} after multiplication by $r^6$ for $n=3$ and $r^4$ for $n\ge5$. The bound on the right is strictly below the required degree on the left for nonzero projected velocity. (b) In four spatial dimensions the example in Sec.~\ref{sec:spatial} has vanishing time and mixed residuals but a strictly negative spatial residual.}\label{fig:degree}
\end{figure*}

\lemmahead{6}{Distinct powers force $Y=0$}
Suppose $n\ne4$. Fix the label and put $L_0=8BI+2K^2$ and $Z=2(\dd B-Kv)$. The self-adjoint operator $L_0$ commutes with $K$, so its orthogonal eigenspaces are preserved by $K$. Write a subscript $\ell$ for projection to the eigenspace of eigenvalue $\ell$. By skewness and $\dot Y=r^2KY$, the quantity $N_\ell=|Y_\ell|^2$ is constant along the worldline.

Set $f=\ell-\beta r^m$. Project \eqref{eq:9}, differentiate and multiply once by $f$. Since $\dot f=\beta mHr^m$,
\[
 f w_\ell=Z_\ell,\qquad f^2 r^2 Y_\ell=-\dot f Z_\ell .
\]
Taking squared norms and using $P=H^2$ gives
\begin{equation}
 N_\ell(\ell-\beta r^m)^4
 =\beta^2m^2|Z_\ell|^2 r^{2m-4}P . \tag{9a}\label{eq:9a}
\end{equation}
No division by $f$ is needed, even where $f=0$. As $r$ traverses an open positive interval, equality forces agreement of Laurent coefficients.

For $n\ge5$, if $N_\ell>0$ the highest power on the left is $4m$, with coefficient $N_\ell\beta^4$. The highest possible power on the right is $2m-4+n=3m$. Since $m>0$, the degrees cannot agree.

For $n=3$, $m=-1$ and $K=-F/2$. The Frobenius bound on the operator norm gives
\[
 \ell\ge (8/3-1/2)F^2>0 .
\]
Multiplying \eqref{eq:9a} by $r^6$ gives $N_\ell r^2(\ell r-\beta)^4=\beta^2|Z_\ell|^2P$. For $N_\ell>0$ the left side has degree six and the right side has degree at most four.
\lead{Conclusion for $n=3$ or $n\ge5$} Every projection vanishes on each fluid line. Hence $Y=0$ and $E_i H=0$ throughout the patch. Now
\[
 0=[E_i,E_j]H=2F_{ij}\dot H
\]
forces $\dot H=0$, since $F$ is nonzero. But \eqref{eq:7} cannot be constant on an interval of $r$. Its nonzero term $Dr^n$ has a power distinct from $0,2,4$. This proves the pointwise exclusion (Fig.~\ref{fig:degree}).

\lead{An equivalent argument without projections}

Put $M=L_0-\beta r^m I$. Differentiating $Mw=Z$ and applying $M$ once more gives
\[
 r^2 M^2Y=-\beta mHr^mZ .
\]
By self-adjointness,
\begin{equation}
 \langle Y,M^4Y\rangle=\beta^2 m^2|Z|^2r^{2m-4}P .\tag{9b}\label{eq:9b}
\end{equation}
Each moment $\langle Y,L_0^jY\rangle$ is constant because $K$ is skew and commutes with $L_0$. The left side is therefore a polynomial in $\beta r^m$ with constant coefficients. For $m>0$ the coefficient of $r^{4m}$ is $\beta^4|Y|^2$, beyond the degree bound on the right. For $m=-1$, multiply by $r^6$. The coefficient of $r^6$ is $|L_0^2Y|^2$, and $L_0$ is positive definite. Either way $Y=0$, as in Lemma 6.

\section{Rigidity in four spatial dimensions}\label{sec:rigid}

\lemmahead{7}{Coincident powers}
When $n=4$, $K=0$, $m=0$, and $\beta=8D$. If $B\ne D$ at a point, then $B\ne D$ on a smaller patch. There \eqref{eq:9} gives $8(B-D)w=2\,\dd B$, so $\dot w_i=E_i H=0$ and the bracket forces $\dot H=0$. By \eqref{eq:7}, $\lambda+Cr^2+(D-B)r^4$ is then constant on an interval of $r$. Hence $C=0$ and $B=D$, contradicting $B\ne D$. Thus in the density gauge $B=D=\epsilon/6>0$, so $\mu>0$. We obtain
\begin{equation}
 \dot a^2=\lambda a^2+C(x),\qquad \mu=\tfrac32 a^{-4}F^2 . \label{eq:10}
\end{equation}
Here $\lambda=\Lambda_*/6$. We now leave the density gauge $a=|\mu|^{-1/4}$. Rescaling $a\mapsto a/k$, $\gamma\mapsto k^2\gamma$ with $k(x)>0$ sends $C\mapsto C/k^2$ and $B\mapsto B/k^4$. Thus $a^{-4}F^2$ is invariant, while $B=D$ is gauge dependent.

\subsection{Why the spatial equations matter}\label{sec:spatial}

For a flat four-dimensional base with coordinates $(x,y,z,z_4)$ consider
\begin{align*}
 b&=\cos x\,\dd y+\sin x\,\dd z,\quad a=e^t+e^{-t}/24,\\
 p&=0,\qquad\Lambda=6,\qquad \rho=3/(4a^4).
\end{align*}
Here we used a constant rescaling of $a$. We find $F^2=1/2$, $\nabla^jF_{ij}=b_i/2$ and $\dot H=1/(6a^2)$. The time and mixed equations \eqref{eq:4}--\eqref{eq:5} agree with the dust source. Yet for the unit vector $X=a^{-1}\partial_{z_4}$, Eq.~\eqref{eq:6} gives
\[
 R(X,X)-\frac{\rho+12}{3}=-\frac{5}{2a^2}-\frac{1}{12a^4}<0 .
\]
The metric fails the spatial field equations. Thus a proof of constant $H$ using only the first two projections would miss a genuine degree of freedom.

\lemmahead{8}{Rigidity in four spatial dimensions}
If $C\ne0$ at any point, shrink the patch and set $k=\sqrt{|C|}$ in the rescaling following \eqref{eq:10}. We have
\[
 \dot a^2=\lambda a^2+\kappa,\qquad \kappa=\operatorname{sgn} C .
\]
Since $\dot a\ne0$, its sign $\sigma$ is fixed locally. Let $A_0$ be the value of $a$ at the chosen point. On a small interval about $A_0$ we have $\lambda A^2+\kappa>0$. Set
\[
 I(A)=\int_{A_0}^{A}\frac{\dd z}{\sigma\sqrt{\lambda z^2+\kappa}} .
\]
Then $\partial_t I(a)=1$, so $I(a(t,x))=t+f(x)$. In the clock $t'=t+f(x)$ we have $a=I^{-1}(t')$ and $\dd t-b=\dd t'-(b+\dd f)$. Rename $b+\dd f$ as $b$, drop primes and write $S_{ij}=\nabla^\gamma_{(i}b_{j)}$. Then
\begin{align*}
 w&=Hb,\qquad H^2=\lambda+\kappa a^{-2},\\
 \dot H&=-\kappa a^{-2},\qquad J=HS+\dot H b\otimes b .
\end{align*}
Substitute into \eqref{eq:6} and subtract $(\mu+2\Lambda_*)a^2\gamma/3$. With $b^2$ denoting $b\otimes b$, we obtain
\begin{align}
 0={}&\Ric^\gamma+3\kappa\gamma+2\lambda(b^2-|b|^2\gamma)\notag\\
 &-H(2S+(\tr_\gamma S)\gamma)\notag\\
 &+a^{-2}\big[2T-\tfrac12 F^2\gamma+
          \kappa(4b^2-|b|^2\gamma)\big]. \label{eq:11}
\end{align}
The functions $1,H,a^{-2}$ are linearly independent along a fluid line, since $H$ varies and $a^{-2}=(H^2-\lambda)/\kappa$. Hence the square bracket must vanish.

A real skew endomorphism of a Euclidean four-space has two rotation blocks. Consequently $2T-\tfrac12 F^2\gamma$ has eigenvalues in pairs. Wherever $b\ne0$, the tensor $4b^2-|b|^2\gamma$ has multiplicities one and three. The two tensors cannot cancel there. This forces $b$ to vanish identically on the patch, contradicting $F\ne0$. Thus $C=0$ everywhere.

\subsection{Local normal form}

We have $H^2=\lambda>0$ on each patch. Since $p$ is constant and $H$ is continuous and nonzero, $H$ is constant on the entire connected mixed region. This proves \eqref{eq:1}. Absorb the spatial factor in $a$ into $\gamma$ so that $a=e^{Ht}$, and put $q=Hb$. Separating the constant and $e^{-2Ht}$ terms in \eqref{eq:6} yields
\begin{align}
 0={}&\Ric^\gamma_{ij}-2\nabla^\gamma_{(i}q_{j)}
 -(\nabla_\gamma^k q_k)\gamma_{ij}\notag\\
 &+2(q_iq_j-|q|^2\gamma_{ij}),\label{eq:12}\\
 T_{ij}={}&\tfrac14 F^2\gamma_{ij},\qquad F=\tfrac12\dd b\ne0 . \label{eq:13}
\end{align}
Equation \eqref{eq:12} sets the symmetric Ricci tensor of the Weyl connection $D\gamma=-2q\otimes\gamma$ to zero~\cite{Calderbank}. The freedom to set $t'=t+f(x)/H$ sends $\gamma$ to $e^{-2f}\gamma$ and $q$ to $q+\dd f$, leaving the spacetime metric unchanged.

The two rotation blocks have equal magnitude by \eqref{eq:13}, equivalently $\star_\gamma F=\pm F$ locally. Since $\dd F=0$, this gives $\nabla_\gamma^j F_{ij}=0$, precisely the remaining mixed equation.

In particular, the magnitude of either block in a physical orthonormal frame is $\sqrt{W}/2$. Along a fluid line both rates decay as $e^{-2Ht}$ in the expanding case even though their ratio stays fixed. The density $\mu$ falls as $e^{-4Ht}$.
Conversely, choose data satisfying \eqref{eq:12}--\eqref{eq:13} with $H\ne0$ constant and $q=Hb$. Set $p$ constant,
\[
 \Lambda=p+6H^2,\qquad \rho=\tfrac32 e^{-4Ht}F^2-p .
\]
Then \eqref{eq:4}--\eqref{eq:6} verify all Einstein equations for \eqref{eq:2} with $a=e^{Ht}$. This proves the claimed local equivalence.

\lead{A topological restriction}
No compact transverse four-manifold without boundary can lie in a mixed region. The pullback of $\dd u^\flat$ is exact and nondegenerate by \eqref{eq:13}. Its square defines a volume form, yet Stokes' theorem makes the integral zero.

\subsection{Construction with a Killing field}

Suppose a choice of clock makes the $\gamma$-dual of $q$ Killing. We use this extra hypothesis only to produce solutions. Away from its zeros choose $q^\sharp=\partial_z$ and set $V=|q|^{-2}$, $A=Vq$. On a local three-dimensional quotient with metric $g_3$ we have
\begin{equation}
 \gamma=Vg_3+V^{-1}A^2,\quad A=\dd z+\alpha,\quad q=A/V .\label{eq:14}
\end{equation}
The coefficients are independent of $z$. Equation \eqref{eq:12} reads $\Ric^\gamma=2g_3$, since $|q|^2\gamma-q\otimes q=g_3$. In an orthonormal coframe, duality of $\dd q=V^{-1}\dd\alpha-V^{-2}\dd V\wedge A$ gives
\begin{equation}
 \dd\alpha=\pm\star_3\dd V,\qquad\Delta_3 V=0 . \label{eq:15}
\end{equation}
The second equation follows by taking $\dd$. The star and Laplacian use $g_3$.

\lead{Ricci reduction}
Write $\bar g=Vg_3$, $f=V^{-1/2}$, $K_0=\dd\alpha$ and $\xi=f^{-1}\partial_z$. For invariant horizontal lifts $X,Y$, the vertical bracket is $-fK_0(X,Y)\xi$, and $[X,\xi]=-X(\log f)\xi$. The Koszul formula gives
\begin{align*}
 \nabla_XY&=(\bar\nabla_XY)^{\rm hor}-\tfrac12 f K_0(X,Y)\xi,\\
 \nabla_X\xi&=\tfrac12 f K_0(X,\cdot)^{\sharp_{\bar g}},\quad
 \nabla_\xi\xi=-\bar\nabla\log f .
\end{align*}
Tracing curvature with $\bar g$ on horizontal indices gives
\begin{align*}
 (\Ric^\gamma)_{ij}^{\rm hor}
 &=\Ric^{\bar g}_{ij}-f^{-1}\bar\nabla_i\bar\nabla_j f
      -\tfrac12 f^2(K_0)_{ik}(K_0)_j{}^k,\\
 \Ric^\gamma(\xi,\xi)&=-f^{-1}\bar\Delta f+\tfrac14 f^2(K_0)_{ij}(K_0)^{ij}.
\end{align*}
The mixed component vanishes since $f^3\star_{\bar g}K_0=\pm V^{-2}\dd V$ is closed. Set $\psi=\tfrac12\log V$, so $\Delta_3\psi=-2|\dd\psi|_3^2$. The first two horizontal terms sum to $\Ric^{g_3}+2(|\dd\psi|_3^2g_3-\dd\psi\otimes\dd\psi)$. The third cancels the correction. The vertical terms cancel with $f^{-1}\bar\Delta f=2V^{-1}|\dd\psi|_3^2$. Thus $\Ric^{g_3}=2g_3$, so $g_3$ is locally unit round.

Conversely, take any positive harmonic $V$ with $\dd V\ne0$ on a patch of the unit three-sphere and solve \eqref{eq:15} locally. Equations \eqref{eq:14} and $b=q/H$ give the required base data. This spatial construction is known in elliptic monopole geometry~\cite{Papadopoulos}. For dust it gives
\[
 \rho=\frac{3e^{-4Ht}}{2H^2}\,\frac{|\dd V|_3^2}{V^4},\qquad \Lambda=6H^2 .
\]

\section{Exact solutions and their invariants}\label{sec:examples}
\begin{figure*}[t]
\centering
\includegraphics[width=\linewidth]{Examples.pdf}
\caption{(a) A marked diameter in either rotation plane of Eq.~\eqref{eq:16} at $x=0$, $c=1/\sqrt{12}$. As the local length doubles, the diameter turns through $2.25$ radians and the density falls by a factor of 16. (b) The slope of $J$ as a function of $X$ determines $c$ through Eq.~\eqref{eq:17}.}\label{fig:family}
\end{figure*}

\subsection{Two spatial dimensions}

In both examples we take dust and use symmetric squares of one-forms. For $t,x>0$ let $u=\partial_t$, $\Lambda=0$, and
\begin{align*}
 g&=-(\dd t-x\,\dd y)^2+
 \tfrac{t^2+x^2}{2}\left(\frac{\dd x^2}{x^2}+\dd y^2\right),\\
 \rho&=\frac{1}{t^2+x^2},\quad
 \Theta=\frac{2t}{t^2+x^2},\quad W=\frac{2x^2}{(t^2+x^2)^2}.
\end{align*}
Here the density drops out of the time equation \eqref{eq:4} after trace reversal. The spatial equation still fixes $\rho$. At $x=1$ a marked infinitesimal radius grows in proportion to $\sqrt{1+t^2}$ and turns by $\arctan t-\arctan t_0$ relative to a nonrotating frame. For the $2+1$ cosmological setting see Ref.~\cite{Barrow}. Appendix~\ref{app:limit} derives this solution as a limit of the family of Vaz and Koehler~\cite{Vaz}. Remmen~\cite{Remmen} treats uniform corotating density with $\Lambda<0$.

\subsection{Four spatial dimensions}

Take $s=e^t>0$, $u=s\partial_s$, $H=1$, $\Lambda=6$. For any real $c$ work where $V=x+c>0$, $|y|<1$, with $\phi,z\in\mathbb R$. Put $L=1+x^2$, $Y=1-y^2$ and
\[
 A=\dd z-y\,\dd\phi,\quad
 g_3=\frac{\dd x^2}{L^2}+\frac{1}{L}\left(\frac{\dd y^2}{Y}+Y\dd\phi^2\right).
\]
Under $x=\cot\chi$, $y=\cos\theta$, this is the unit round metric. In orientation $(x,y,\phi)$, $\dd A=-\star_3\dd V$. Thus
\begin{align}
 g&=-\left(\frac{\dd s}{s}-\frac{A}{V}\right)^2+
       s^2\left(Vg_3+\frac{A^2}{V}\right),\notag\\
 \rho&=\frac{3L^2}{2s^4V^4},\qquad \Theta=4,\qquad W=\frac{L^2}{s^4V^4}. \label{eq:16}
\end{align}
The spatial family, including the additive constant, appears up to conventions in Ref.~\cite{Papadopoulos}, Eqs.~(4.3)--(4.4). For $c=0$ compare Ref.~\cite{Grover}, Eqs.~(3.44)--(3.47), in a different spacetime theory.

One may absorb the cosmological term into the source. The same metric then has $\tilde p=-6$, $\tilde\rho=\rho+6$ and $\tilde\rho+\tilde p=\rho>0$ at zero explicit cosmological constant. Thus \eqref{eq:16} contradicts the stated geodesic exclusion in Ref.~\cite{Hu}, Sec.~6.4, even in that convention.

\subsection{Rotation in the two planes}
A $\gamma$-orthonormal coframe is
\begin{align*}
 e^1&=\frac{\sqrt V}{L}\dd x,\quad e^2=\sqrt{\frac{V}{LY}}\dd y,\\
 e^3&=\sqrt{\frac{VY}{L}}\dd\phi,\quad e^4=\frac{A}{\sqrt V}.
\end{align*}
In this frame the rotation form is
\[
 2F=-\frac{L}{V^2}(e^1\wedge e^4+e^2\wedge e^3).
\]
The angular rate in each oriented plane is $-L/(2s^2V^2)$. The two rotations therefore have equal magnitude, precisely the possibility illustrated by $J_0\oplus J_0$ in the introduction. At the label in Fig.~\ref{fig:family}, integrating from $t=0$ gives angle $-3(1-e^{-2t})$. These are infinitesimal separations along one flow line. The calculation makes no assumption about the shape of a finite cloud.

\subsection{Distinguishing members of the family}
Can a change of coordinates remove $c$ in \eqref{eq:16}? Use the spatial inner product $\langle\alpha,\eta\rangle_h=(g^{ab}+u^au^b)\alpha_a\eta_b$ and set $\nu=\sqrt W=L/(s^2 V^2)$. Define scalars
\begin{align*}
 X&=\frac{|\dd\log\rho|_h^2}{16\nu}=\frac{1+c^2}{V},\\
 Z&=\frac{|\dd\log X|_h^2}{\nu}=\frac{L}{V},\qquad J=X(Z-X).
\end{align*}
Indeed the horizontal derivative of $\log\rho$ is $(4x/L-4/V)\dd x-4A/V$. Squaring with $s^{-2}\gamma^{-1}$ gives the first identity, and $\dd\log X=-\dd x/V$ gives the second. Thus
\begin{equation}
 J=1+c^2-2cX,\qquad
 c=-\frac{\langle\dd J,\dd X\rangle_h}{2|\dd X|_h^2}. \label{eq:17}
\end{equation}
The denominator is positive on the patch. All ingredients are intrinsic to the dust solution. In particular, a local isometry respecting the dust cannot identify two distinct values of $c$ at this normalization. This distinguishes a continuous family within the special construction, leaving the general base equations \eqref{eq:12}--\eqref{eq:13} to be classified.

Mantica and Molinari~\cite{Mantica} obtain a related restriction in arbitrary dimension when the spatial gradient of the density vanishes. Equation \eqref{eq:17} instead gives
\[
 |\dd\log\rho|_h^2=16\sqrt W(1+c^2)/V>0
\]
for \eqref{eq:16}, so that additional hypothesis fails here.

\lead{Scalar conditions}
In any mixed dust region with $n=4$, the spacetime scalars obey
\[
 3\Theta^2=8\Lambda,\qquad
 R-\frac{10}{3}\Lambda=W=\frac{2}{3}\rho,
\]
where $R$ is the spacetime scalar curvature. These follow from \eqref{eq:1} and the trace of Einstein's equation. Failure of either test rules out a candidate. Passing both still leaves the tensor equations to check.

\section{Geometry of the four-dimensional base}\label{sec:geometry}

We now ask whether every four-dimensional base in \eqref{eq:12}--\eqref{eq:13} admits three compatible complex structures satisfying the quaternion relations. The answer for the conformal class is negative. Here compatibility requires that the three integrable complex structures be orthogonal for $\gamma$. We make no claim about unrelated structures on the underlying open set.

\lead{Bach-flat corollary}
Write $\Phi=\dd q=2HF$ for the Faraday form of the Weyl connection $D$ on the base. Equation \eqref{eq:12} is $\Ric^D_{(ab)}=0$, hence $D$ is Einstein--Weyl with $s^D=\operatorname{scal}^D=0$. Equation \eqref{eq:13} permits a local orientation with $\Phi^-=0$, where $\Phi^\pm=(\Phi\pm\star_\gamma\Phi)/2$. For the relation to conformal curvature see also Ref.~\cite{Bach}. In Calderbank's normalization~\cite{Calderbank}, Thm.~4.4, the Bach tensor is
\begin{align}
 \mathcal B(X,Y)={}&\tfrac1{12}(D^2s^D)_{(X,Y)}\notag\\
 &-\langle\iota_X\Phi^+,\iota_Y\Phi^-\rangle
 -\langle\iota_Y\Phi^+,\iota_X\Phi^-\rangle .\label{eq:18}
\end{align}
Every term vanishes. Conversely, for \eqref{eq:12} with $\dd q\ne0$, Bach flatness implies \eqref{eq:13} by the same theorem. This identifies the local base data for fixed $H\ne0$ as scalar-flat Einstein--Weyl structures with vanishing Bach tensor and nowhere zero Faraday form.

\lead{Compatibility with a hypercomplex triple}
The criterion of Pedersen and Swann~\cite{PedersenSwann,CalderbankPedersen} additionally requires the corresponding half of the conformal Weyl tensor to vanish for $D$ to be the Obata connection. More generally, a hyperhermitian four-metric must have one vanishing Weyl half~\cite{Boyer}. See also Ref.~\cite{Dunajski}. The spherical monopoles \eqref{eq:14}--\eqref{eq:15} belong to the hypercomplex construction~\cite{CalderbankPedersen,Gauduchon}. To leave this class we will make both Weyl halves nonzero.

\subsection{Local analytic construction}

Use an auxiliary coordinate $v$ on the base, distinct from the fluid time. Seek
\begin{equation}
 \gamma=\dd v^2+h(v),\quad q=q_i\dd x^i,\quad K=\tfrac12\partial_v h . \label{eq:19}
\end{equation}
Here $h(v)$ is a metric in $(x,y,z)$, $q_v=0$ and $K$ now denotes the second fundamental form of a three-slice. Choose orientation $\dd v\wedge\mathrm{vol}_h$ and set
\begin{equation}
 \partial_v q=\star_h\dd_3 q .\label{eq:20}
\end{equation}
Thus $\Phi$ is self-dual and closed, hence divergence-free. Denote the left-hand tensor of \eqref{eq:12} by $E$ and its trace reversal by $P=E-\frac12(\tr_\gamma E)\gamma$. With $\nabla$ the Levi-Civita connection of $\gamma$,
\begin{align}
 P_{ab}={}&G^\gamma_{ab}-2\nabla_{(a}q_{b)}
       +2q_aq_b\notag\\
     &+(2\nabla^c q_c+|q|^2)\gamma_{ab}. \label{eq:21}
\end{align}
Solve $P_{ij}=0$ for $\partial_v K$. Its principal map is $U\mapsto-U+(\tr_h U)h$, with inverse $V\mapsto-V+\tfrac12(\tr_h V)h$. This follows from the terms $-\partial_v K_{ij}$ in $\Ric^\gamma_{ij}$ and $-2\tr_h\partial_v K$ in the scalar curvature. All other terms contain at most first normal derivatives of $h$. The equation for $q$ is already solved for its normal derivative.
Adjoin $U_i=\partial_i h$ with $\partial_v U_i=2\partial_i K$, so $U_i-\partial_i h$ stays zero. Equations \eqref{eq:19}--\eqref{eq:21} now form a first-order quasilinear system solved for the normal derivatives, with analytic coefficients for $h>0$. After subtracting the analytic initial data, Cauchy--Kovalevskaya~\cite{Renardy} gives a unique local analytic solution. This construction gives no global extension.

\lead{Propagation of the constraints}
The contracted Bianchi identity and commutation on $q$ give
\begin{equation}
 \nabla^a P_{ab}=-\nabla^a\Phi_{ab}-2 E_{ba}q^a .\label{eq:22}
\end{equation}
Indeed the derivative terms linear in $q$ give $-\nabla^a\Phi_{ab}-2\Ric^\gamma_{ba}q^a$. The quadratic terms contribute $2(\nabla^a q_a)q_b+4q^a\nabla_{(a}q_{b)}$. The first term of \eqref{eq:22} vanishes by \eqref{eq:20}. Put $C=P_{vv}$, $J_i=P_{vi}$, $k=\tr_h K$ and $\bar\nabla=\nabla^h$. Since $E=P-\tfrac12(\tr_\gamma P)\gamma$ and $P_{ij}=0$, we obtain
\begin{align*}
 \partial_v C&=-\bar\nabla^iJ_i-kC-2q^iJ_i,\\
 \partial_v J_i&=-kJ_i+Cq_i .
\end{align*}
By analytic uniqueness~\cite{Renardy}, zero initial constraints remain zero. Gauss--Codazzi on the initial slice $v=0$ gives
\begin{align}
 0=P_{vv}={}&\tfrac12(k^2-|K|^2-R_h)
       +2\bar\nabla^iq_i+|q|^2,\notag\\
 0=P_{vi}={}&\bar\nabla^j K_{ji}-\partial_i k
          -(\star_h\dd_3q)_i+2K_i{}^j q_j . \label{eq:23}
\end{align}
Here $R_h$ is the scalar curvature of $h$. Choose Euclidean $h$, $q=x\,\dd y$ and any analytic function $f(x)$ with $f(0)\ne0$. Define
\begin{align}
 L'&=1-2xf,\quad L(0)=0,\quad A=f^2+L^2-x^2,\notag\\
 K&=\begin{pmatrix}A&0&L\\0&0&f\\ L&f&1\end{pmatrix} .\label{eq:24}
\end{align}
Since $\star_h\dd_3q=\dd z$, the scalar constraint is $A-L^2-f^2+x^2=0$ and the vector constraint is $(0,0,L'-1+2xf)=0$. Initially $\Phi=\dd v\wedge\dd z+\dd x\wedge\dd y$, so $\Phi\ne0$ persists locally.

\lead{Curvature at the origin}
Write $0$ for the $v$ index and set $a=f(0)$. Here $q=0$ and $\operatorname{div}q=0$, so \eqref{eq:12} gives $\Ric^\gamma_{11}=0$ and zero scalar curvature. Use $\mathcal R_{ij,kl}=\langle R(e_i,e_j)e_l,e_k\rangle$. Gauss gives $\mathcal R_{12,12}=0$, $\mathcal R_{13,13}=-a^2$ and $\mathcal R_{23,23}=a^2$. Thus $\mathcal R_{01,01}=a^2$, and Codazzi gives $\mathcal R_{01,23}=0$ since $K$ depends only on $x$. For $\eta_\pm=(e^0\wedge e^1\pm e^2\wedge e^3)/\sqrt2$,
\begin{equation}
 \langle\mathcal W^\pm\eta_\pm,\eta_\pm\rangle=a^2>0 .\label{eq:25}
\end{equation}
Indeed the scalar term vanishes and trace-free Ricci interchanges the two halves of $\Lambda^2$. Thus neither orientation admits a compatible hypercomplex triple. By continuity this obstruction holds near the origin. The converse following \eqref{eq:13} lifts the data to mixed dust with $H=1$, $b=q$, $p=0$, $\Lambda=6$ and initial $\rho|_{t=v=0}=3/2$.

For $f=1$, in the bases $(e^{0i}\pm\star e^{0i})/\sqrt2$ for $i=1,2,3$, direct evaluation at the origin gives
\begin{equation}
 \mathcal W^+=\begin{pmatrix}1&1&0\\1&-1&1\\0&1&0\end{pmatrix},\qquad
 \mathcal W^-=\begin{pmatrix}1&0&0\\0&-1&1\\0&1&0\end{pmatrix}.
\label{eq:26}\end{equation}

\subsection{Comparison with earlier examples}
The duality condition on $\Phi$ in \eqref{eq:18} matters. Belgun and Moroianu~\cite{Belgun} give scalar-flat Einstein--Weyl structures without a compatible hypercomplex triple. For their product $g_1+e^{2f}g_2$, the adapted Weyl form in our convention is $q=-\dd_1 f$, as follows by requiring both factors to be parallel. Their example $f=x_1x_3$ gives
\[
 \Phi=\dd x_1\wedge\dd x_3,\qquad\Phi\wedge\Phi=0 .
\]
A nonzero two-form with $\star\Phi=\pm\Phi$ has nonzero square in Euclidean signature. This example fails \eqref{eq:13}.

In Ref.~\cite{Bonneau}, Eq.~(32) has one vanishing Weyl half. In Eq.~(33) of the same paper, putting $r=1/u$ and multiplying the metric by $u^4$ gives the profile $1+\kappa/(6u^2)+\nu/(48u^4)$ of that same Eq.~(32), with $\lambda=\kappa/48$ and $\mu=\nu/768$ in his notation. Inversion reverses orientation. Both branches are half-flat, which \eqref{eq:25} excludes here.

\subsection{Holonomy of the transverse connection}
For $f=1$ in \eqref{eq:24}, the restricted holonomy algebra of $D$ on the tangent bundle of the base is the entire conformal algebra
\begin{equation}
 \mathfrak{hol}(D)=\mathbb R I\oplus\mathfrak{so}(4)=\mathfrak{co}(4).
 \label{eq:27}
\end{equation}

At the origin, $\gamma=I$ and $q=0$. Write $B_{ij}=\partial_iq_j$. Equation \eqref{eq:20} and the initial data give $B_{03}=B_{12}=1$, with all other entries zero, so $\Ric^\gamma=B+B^{\mathsf T}$. On the flat initial slice we have
\[
 K=\begin{pmatrix}1&0&0\\0&0&1\\0&1&1\end{pmatrix},
 \quad\partial_1 K_{13}=\partial_1 K_{31}=1 .
\]
All other spatial derivatives of $K$ vanish at this point. For spatial indices the curvature convention above \eqref{eq:25} gives
\begin{align*}
 \mathcal R_{ij,kl}&=K_{il}K_{jk}-K_{ik}K_{jl},\\
 \mathcal R_{0i,jk}&=-\partial_jK_{ki}+\partial_kK_{ji},\\
 \mathcal R_{0i,0j}&=\Ric^\gamma_{ij}-\sum_{a=1}^3\mathcal R_{ai,aj}.
\end{align*}
Since $D_XY-\nabla_XY=q(X)Y+q(Y)X-\gamma(X,Y)q^\sharp$, differentiation at $q=0$ yields $M_{ij}=R^D(e_i,e_j)$ with
\begin{align*}
 (M_{ij})^k{}_l={}&\mathcal R_{ij,kl}+\delta_{kl}(B_{ij}-B_{ji})\\
 &+\delta_{kj}B_{il}-\delta_{ki}B_{jl}-\delta_{jl}B_{ik}+\delta_{il}B_{jk}.
\end{align*}

Represent each matrix by $\tr M/4$ and upper entries $01$, $02$, $03$, $12$, $13$, $23$. The columns are the six $M_{ij}$ in this order followed by $[M_{01},M_{02}]$. Thus
\begin{equation}
 \begin{pmatrix}
 0&0&1&1&0&0&0\\
 1&1&0&0&-1&0&0\\
 0&-1&1&0&0&0&0\\
 0&1&0&0&0&0&0\\
 0&0&0&0&-1&0&1\\
 0&0&0&-1&-1&0&-1\\
 0&1&0&0&-1&1&0
 \end{pmatrix}
 \quad\det=-2 . \label{eq:28}
\end{equation}
Ambrose--Singer~\cite{Ambrose} places the curvature endomorphisms in the holonomy algebra, which is closed under brackets. The rank is seven, proving \eqref{eq:27} and excluding a proper $D$-parallel splitting. Equation \eqref{eq:25} excludes compatible triples even for a different Obata connection.

\begin{figure*}[t]
\centering
\includegraphics[width=\linewidth]{Chronology.pdf}
\caption{The loop in Eq.~\eqref{eq:31}. (a) Projection onto the $(y,\phi)$ plane with color indicating $z$. (b) The rescaled norm $64g(T,T)$ is negative throughout at $s=1/4$, changes sign at $s=1/3$, and is positive throughout at $s=2/5$.}\label{fig:loop}
\end{figure*}

\section{Chronology and completeness of the fluid flow}\label{sec:chronology}

A spacetime is chronological if it has no closed timelike curve. Rotating dust has long supplied counterexamples to chronology~\cite{Godel}. We give a condition under which every mixed solution of \eqref{eq:12}--\eqref{eq:13} violates chronology.

\par\medskip\noindent\textbf{Corollary 1.}\enspace
Consider a connected mixed region in four spatial dimensions under the hypotheses of Theorem~1. If every fluid worldline remains in this region for arbitrarily long proper time toward the shrinking end, the region contains a contractible closed timelike curve. The required direction is the past for $H>0$ and the future for $H<0$.

\lead{Proof}
Set $\alpha=-u^\flat$ and $h=g+\alpha\otimes\alpha$. Write $\varphi_\tau$ for the proper-time flow of $u$. As in \eqref{eq:2}, $\Lie_u\alpha=0$ and $\Lie_u h=2Hh$. Since $H$ is constant, integration gives
\begin{equation}
 \varphi_\tau^* g=-\alpha\otimes\alpha+e^{2H\tau} h . \label{eq:29}
\end{equation}
In a small flow box $\alpha=\dd t-b(x)$. Since $\dd b\ne0$, take a small two-disk in the label space on which $\dd b$ has a strict sign. Parameterize its boundary by $x(\sigma)$ of period one. By Stokes' theorem, choose the orientation so that $k=-\oint b>0$. Lift this boundary to a loop $\ell(\sigma)=(t(\sigma),x(\sigma))$ by solving
\[
 t'(\sigma)=b(x'(\sigma))+k .
\]
The right-hand side integrates to zero in one period. The time oscillation is bounded by $2\sup |b|_\gamma$ times the boundary length. Taking the disk small and choosing the integration constant keeps the lift in a contractible box.

Now $\alpha(\ell')=k$ and $M=\max_\sigma h(\ell',\ell')$ is positive and finite. The transported loop $\ell_\tau=\varphi_\tau\circ\ell$ satisfies
\begin{align}
 g(\ell_\tau',\ell_\tau')&\le-k^2+e^{2H\tau}M,\notag\\
 g(u,\ell_\tau')&=-k<0. \label{eq:30}
\end{align}
Choose $\tau=\log(k^2/(M+k^2))/(2H)$. The bound becomes $-k^4/(M+k^2)<0$. The hypothesis ensures this finite shift and all intermediate shifts exist. Hence the new loop is future timelike and homotopic to the original contractible loop. \hfill$\square$

\subsection{A closed curve in the explicit solution}
In \eqref{eq:16}, fix $x=1$, $c=0$ and $s>0$. Let $\eta$ run from $0$ to $2\pi$ and take
\begin{equation}
 y=\tfrac12\cos\eta,\quad \phi=\tfrac12\sin\eta,\quad
 z=\tfrac1{16}\sin(2\eta). \label{eq:31}
\end{equation}
The loop closes on the unwrapped chart (Fig.~\ref{fig:loop}). Its tangent $T$ with parameter $\eta$ satisfies $A(T)=g(u,T)=-1/8$. For $C=\cos^2\eta$,
\begin{align*}
 G&=g_3(T,T)=\tfrac18\left[\frac{1-C}{1-C/4}+C(1-C/4)\right],\\
 g(T,T)&=-1/64+s^2(G+1/64).
\end{align*}
On $[0,1]$, $8G'=1-C/2-12/(4-C)^2$ decreases through zero. Thus $G$ has minimum $G(1)=3/32$ and maximum $0.129328$ to six decimal places. For an exact bound use
\[
 \frac{29}{224}-G=\frac{(7C-2)^2}{896}+\frac{3C^3}{128(4-C)}\ge0 .
\]
At $s=1/4$ this gives $g(T,T)\le-47/7168$.

\lead{A lift with varying time}
Keep $y,\phi$ and set $z=0$. Now $b(T)=-C/4$ has mean $-1/8$. Taking $t=t_0-\tfrac1{16}\sin(2\eta)$ gives $g(T,T)=-1/64+e^{2t}Q$, where
\[
 Q=G+\frac{C^2}{16}=\frac18+\frac{C(4-C^2)}{32(4-C)} .
\]
Thus $1/8\le Q\le5/32$ since $4-C-C(4-C^2)=(1-C)(4-C-C^2)\ge0$. Using $7/8\le e^{2(t-t_0)}\le8/7$ gives $g(T,T)\ge3/32$ at $t_0=0$ and $g(T,T)\le-19/2240$ at $t_0=-\log 5$. This shift makes the loop timelike.

\subsection{Scope of the obstruction}
For G\"odel-type and stationary flows see Refs.~\cite{Gleiser,Harris}. Here contraction uniformly shrinks the spatial term without requiring a global transverse slice.

Chronology excludes the stated completeness, but small patches can be causal. In the clock of \eqref{eq:2} with $a=e^{Ht}$,
\[
 g^{-1}(\dd t,\dd t)=-1+e^{-2Ht}|b|_\gamma^2 .
\]
Where $|b|_\gamma$ is bounded, $t$ is a time function on the subregion where $Ht$ is sufficiently large. Leaving a patch in finite proper time need not signal a curvature singularity.

\section{Discussion}\label{sec:discussion}

The restriction to two and four spatial dimensions has two different origins. In two dimensions the density makes no contribution to $R_{uu}$. In four dimensions it has exactly the same scaling as $W$. In every other dimension the transport equation turns the mismatch into a contradiction even when the expansion and density initially vary from line to line.

When $n=4$, the spatial equations force the two rotation rates to have equal magnitude and fix the expansion rate in terms of $\Lambda-p$. The resulting data include the elliptic monopoles of Ref.~\cite{Papadopoulos}, but the construction in Sec.~\ref{sec:geometry} shows that compatible hypercomplex structures are not required. The chronology obstruction uses only the nonzero circulation and the uniform contraction along the flow. It requires no periodic identification of a coordinate. Appendix~\ref{app:physical} distinguishes completeness of the fluid lines from null completeness in the explicit example.

For accelerating fluids the pressure gradient need not vanish in the rest space. The constant-pressure reduction in Lemma~1 then fails, so the argument leaves the dimensional conjecture for general barotropic fluids in Ref.~\cite{Bassett} unresolved.

\section*{Data Availability}
The derivations are given in this article. The symbolic checks, partial Lean formalization, and recorded outputs are publicly available in the source and verification archive of Ref.~\cite{Archive}. Appendix~\ref{app:checks} specifies their scope.

\section*{Funding}
This research received no external funding.

\section*{Conflicts of Interest}
The author declares no competing interests.

\section*{AI Use Disclosure}
The author used OpenAI ChatGPT and Codex (\mbox{6.3 Astra}) to assist with derivations, code, figures, literature searches, and manuscript preparation. Anthropic Claude (\mbox{Fable 5.2}) assisted with a separate recomputation and editing. The author checked the proof line by line, reviewed selected derivations, directed computational audits across multiple machines and models, and reviewed the results. Appendix~\ref{app:checks} describes the scope and assumptions of these checks.

\appendix
\section{Limit of a rotating dust family}\label{app:limit}

The $2+1$ dust metric of Sec.~\ref{sec:examples} is a local $\Lambda\to0^-$ limit of Vaz and Koehler~\cite{Vaz}. Changing signature in their Eqs.~(9), (13), and (14) gives
\[
 g=-(\dd t-K\,\dd\phi)^2+
 P(t,r)\left(\frac{\dd r^2}{W_{\rm VK}^2}+\dd\phi^2\right),
\]
where $P=R^2+K^2$. Common scaling of the rest metric gives zero shear. The expansion is $\dot P/P$ and $\dd u^\flat=K'\dd r\wedge\dd\phi$.

Write the physical cosmological constant as $-a^2$, $a>0$. Take $K=W_{\rm VK}=r=x>0$, $H_0=0$, the primitive $\int(K/W_{\rm VK})\,\dd r=x$ and phase $Q=-\pi/2$ in their Eqs.~(19) and (25). Then
\begin{align*}
 E&=ax\coth(2ax),\\
 P&=\frac{x[\cosh(2ax)-\cos(2at)]}{2a\sinh(2ax)},\\
 \rho&=(-2E^2+2E+2a^2x^2)/P .
\end{align*}
As $a\to0^+$, $E\to1/2$ and $P\to(x^2+t^2)/2$. Setting $y=\phi$ locally gives exactly that metric, including $\rho$, $\Theta$ and $W=x^2/(2P^2)$ in the limit.

\section{Physical properties of the five-dimensional example}\label{app:physical}

In \eqref{eq:16} the dust alone satisfies the null, weak, dominant and strong energy conditions. Including $\Lambda=6$ in the effective stress tensor gives density $\rho+6$ and four equal pressures $-6$. The first three still hold. For any unit timelike $v$,
\begin{align*}
 \Ric(v,v)&=\Ric(u,u)+\rho\big[g(u,v)^2-1\big],\\
 \Ric(u,u)&=\tfrac13(2\rho-12).
\end{align*}
The bracket is nonnegative, so the effective strong energy condition holds exactly when $\rho\ge6$. Since $\rho\propto s^{-4}$ along each fluid worldline, it fails at late times.

\lead{Angular motion}
At fixed $s,x,y,z$, the angular tangent in \eqref{eq:16} has squared norm
\[
 g_{\phi\phi}=\frac{s^2 VY}{L}+\frac{s^2 y^2}{V}-\frac{y^2}{V^2}.
\]
It is timelike below the threshold $s^2=y^2/[V^2(VY/L+y^2/V)]$. Such an orbit would be closed only with a periodic identification of $\phi$. The loop \eqref{eq:31} closes even on the unwrapped chart.

\lead{A finite affine endpoint of this chart}
On the full coordinate domain of \eqref{eq:16} take $y=0$ and $\phi$ constant. Write $w=V^{-1/2}$ and $P=(1-cw^2)^2+w^4$. Near $w=0$ take $s=e^t>w$. Primes now mean affine derivatives. Vanishing momentum along $z$ gives
\[
 0=w^2[t'+(s^2-w^2)z'],\qquad
 z'=-t'/(s^2-w^2).
\]
The $y$ equation and $\phi$ momentum vanish. Eliminating $z'$ in the kinetic form gives the reduced metric
\[
 -\frac{s^2}{s^2-w^2}\,\dd t^2+\frac{4s^2}{P^2}\,\dd w^2.
\]
Indeed $\dd x=-2w^{-3}\dd w$ and $L=P/w^4$. Differentiation after substitution introduces no extra term because the derivative with respect to $z'$ is zero.

The reduced metric is smooth and Lorentzian at $w=0$. Choose a nonzero null tangent there with $w'>0$. The local affine geodesic for the reduced metric on the side $w>0$ lifts by the displayed $z'$ equation. It reaches $x=+\infty$ in finite affine parameter and has no endpoint in the stated chart. As $s\to s_*>0$, $\rho\to3/(2s_*^4)$. This proves null incompleteness of the chart. It does not settle extendibility of the full metric or imply a curvature singularity. Fluid lines at fixed labels still have all proper times on that domain.

\section{Methods and scope of verification}\label{app:checks}

The \texttt{anc/} directory in Ref.~\cite{Archive} contains the scripts, build records, and reproduction instructions. Equation~\eqref{eq:9b} was numbered (26) in that release. The metric \eqref{eq:16}, holonomy calculation \eqref{eq:28}, and loop \eqref{eq:31} retain their numbers.

ChatGPT and Codex assisted with symbolic manipulations and the implementation of the tests and partial formalization. Claude was used for a separate recomputation. We tested the resulting expressions against direct tensor calculations, including controls in which a sign or shift was deliberately changed.

\lead{Checking the dimensional obstruction}
For $n\ge5$ follow \eqref{eq:4}--\eqref{eq:5} through \eqref{eq:7}--\eqref{eq:9a}. The decisive cancellation in differentiating \eqref{eq:8} is
\[
 \mathcal A r^2 Y+2\dot H Y=0.
\]
After multiplying \eqref{eq:9a} by $r^4$, the two highest possible powers for $m=n-4>0$ are $4m+4$ and $3m+4$. A nonzero projection would force equality of unequal degrees. The bracket then forces $\dot H=0$, contradicting \eqref{eq:7}. The case $n=4$ also requires \eqref{eq:6}. The archived Lean guide gives an alternative proof by twice differentiating its trace-free part.

\lead{Symbolic and finite checks}
The Python 3.12.16 and SymPy 1.14.0 checks comprise 19 scripts, an auxiliary audit, and a check of the angular norm, radial reduction, and energy condition in Appendix~\ref{app:physical}. Direct differentiation gives zero for all nine components of the Einstein residual in $2+1$ dimensions and all 25 in $4+1$. Two frame calculations check 380 and 660 components, respectively.

For $f=1$ in \eqref{eq:24} the scripts construct fifth-order normal Taylor data. They test both Weyl blocks at the origin, all 16 Bach components on the initial slice and 25 dust equations through total order three. Setting $L=x$ gives the predicted $P_{vz}=2x$. Two calculations give determinant $-2$ for \eqref{eq:28}. The loop bounds are checked algebraically.

\lead{Scope of the Lean build}
The archived build logs for Lean 4.19.0 on x86-64 Linux cover 72 modules. All 199 named axiom reports use subsets of \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

Lean proves exclusion and connected rigidity from compatible proper-time charts. The conservation proof takes the differential Bianchi identity and curvature symmetries as inputs. For every real $c$, \texttt{Metric4.globalExamples} verifies \eqref{eq:16} in its frame, a contractible closed timelike curve and an incomplete affine null geodesic on the full chart.

The more general chronology proof requires a flow variation. The Bach argument uses \eqref{eq:18}. Lean checks initial data, constraint recursions, curvature and rank calculations. Derivation of these geometric inputs, analytic realization and the full manifold, hypercomplex and holonomy arguments remain outside the formalization.

\end{document}